\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[section]{placeins}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\microtypesetup{expansion=false}

\newtheorem{theorem}{Theorem}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RA}{\mathrm{RA}}
\newcommand{\MP}{\mathrm{MP}}
\newcommand{\FS}{\mathrm{FS}}

\title{Fitch parsimony on a molecular clock is at least as accurate\\ as a single taxon if and only if
there are at most eight states}
\author{}
\date{}
\hypersetup{pdfauthor={},pdfcreator={},pdfproducer={},pdftitle={}}
\begin{document}
\maketitle

\begin{abstract}
Li, Steel and Zhang asked whether, on a molecular clock, Fitch parsimony using all leaves
reconstructs the root at least as accurately as any single leaf under a symmetric substitution model.
For the symmetric $r$-state model on finite rooted binary trees with nonnegative finite edge lengths
and uniform final tie breaking, the guarantee holds exactly for $2\le r\le8$.
A three-leaf clock tree violates it for every $r\ge9$.
For the comparison with the coin-toss method posed by Herbst, Li and Steel on arbitrary rooted
binary trees, the guarantee holds exactly for $2\le r\le5$.
The same three-leaf tree shape explains both cutoffs. When two sister leaves disagree,
Fitch passes both states to the root. If the third leaf carries a different state,
Fitch selects that state with probability $1/3$ whereas the coin toss selects it with probability $1/2$.
A molecular clock constrains how informative the sister pair can be relative to
the third leaf. We prove the bounds by tracking the size of each Fitch set and
whether it contains the true state. With at least three leaves and positive
edge lengths, each guarantee is strict throughout its range. Lean~4 verifies
both classifications, the strict inequalities, the three-leaf gap formula
and the coin-toss identity.
\end{abstract}

\section{Introduction}

Suppose we observe a character at the leaves of a rooted phylogenetic tree.
How accurately can we infer its state at the root? Maximum parsimony (MP)
uses the first pass of the Fitch algorithm \cite{Fitch71,Hartigan73}.
Each leaf passes up the singleton containing its observed state. At each
internal vertex, the two child sets $A$ and $B$ merge to form $A\odot B$.
We take their intersection if they have a state in common and their union
otherwise. At the root we choose uniformly from the resulting set.
The probability of choosing the true root state is the \emph{reconstruction
accuracy} $\RA_{\MP}(T)$.

We use the symmetric $r$-state model $N_r$ (the Neyman model, or Jukes--Cantor
when $r=4$). An edge of length $t_e$ expected substitutions per site has
nontrivial transition eigenvalue $\lambda_e=\exp(-rt_e/(r-1))$.
One way to generate the child state is to copy the parent with probability
$\lambda_e$ and otherwise draw uniformly from all $r$ states, including the
parent's. On a \emph{molecular clock} every path from the root to a leaf
has the same length, or equivalently the same product of edge eigenvalues.
Such a tree is \emph{ultrametric}.

Li, Steel and Zhang \cite{LSZ08} showed that adding a taxon can
reduce $\RA_{\MP}$. On a molecular clock, however, they conjectured that using all taxa is never worse
than using any single taxon $x$. In symbols,
\begin{equation}\label{eq:lsz}
\RA_{\MP}(T)\ \ge\ \RA(\{x\})\qquad\text{for every ultrametric binary tree }T.
\end{equation}
Fischer and Thatte proved \eqref{eq:lsz} for $r=2$ \cite{FT09}. Herbst and Fischer proved it
for $r=3$ and $r=4$ by analysing the $2^r-1$ possible Fitch sets, showed that pairs of taxa
give the same bound, and conjectured the extension to $r>4$ \cite[Section~5]{HF18}.
This extension is entry 328 of \emph{AIM --- Open Applied Problems} \cite{AIM}.
Jin \cite{Jin} disproved the extension at $r=20$.

His tree has just three leaves, $((x,y),z)$. The sister leaves $x,y$ form a \emph{cherry}. The \emph{stem} joins their
parent to the root, whose other child is the outgroup leaf $z$.
Jin took stem eigenvalue $1/16$ and cherry-edge eigenvalues $4/5$, so the
clock fixes the outgroup eigenvalue at $1/20$. Theorem~\ref{thm:neg} recovers
the deficit $\RA(\{x\})-\RA_{\MP}(T)=39/400-38829/400000=171/400000$. Which alphabet sizes still
admit a universal guarantee?

A second question helps locate the cutoff. The \emph{coin-toss} method
$\varphi$ of Herbst, Li and Steel \cite{HLS19} passes up one state at each
vertex by choosing either child with equal probability. Equivalently, start
at the root and follow fair coin tosses down to a leaf. On $((x,y),z)$
this selects $z$ with probability $1/2$ and each of $x,y$ with probability
$1/4$. If the three observed states differ, Fitch instead chooses each with
probability $1/3$. If the cherry states agree, the two methods give the same
distribution. If they disagree and $z$ matches one of them, Fitch selects
the repeated state with certainty.

Herbst, Li and Steel proved $\RA_{\MP}(T)\ge\RA_\varphi(T)$ on every tree
for $r=2$ and asked whether it holds for all $r$ (Conjecture~1).
On a clock, every leaf has the same accuracy, so the choice of leaf weights
makes no difference and $\RA_\varphi(T)=\RA(\{x\})$. Thus the coin-toss
conjecture implies \eqref{eq:lsz}.

Throughout, $r\ge2$ is an integer. Edge lengths are finite and nonnegative. The two
statements below classify the alphabet sizes for which a comparison holds uniformly.

\begin{theoremA}
$\RA_{\MP}(T)\ge\RA_\varphi(T)$ holds for every rooted binary tree and every choice of branch lengths if
and only if $r\le5$.
\end{theoremA}
\paragraph{Idea of the proof.} Compare each child's set with a uniformly random
set of the same size. Through five states, a merge retains at least half of
each child's excess accuracy above chance, after transmission along its edge.
That is enough to match the coin toss. At six states a nearly random cherry
can reduce the contribution of a perfectly informative outgroup below half.

\begin{theoremB}
Inequality \eqref{eq:lsz} holds for every rooted binary ultrametric tree if and only if $r\le8$.
\end{theoremB}

\paragraph{Idea of the proof.} A clock rules out pairing a nearly random
cherry with a perfect outgroup. It also links the frequency of two-state
sets to the information they carry. At six, seven and eight states we
preserve this link by proving an extra inequality at every vertex.
At nine states the guarantee fails even when the sister leaves usually
agree. Take a long stem with eigenvalue $a=1/100$ and short cherry edges
with eigenvalue $b=9/10$. The same example works for every $r\ge9$.

\paragraph{Formalization and scope.} Both theorems concern all finite rooted
binary trees in their stated domains, for each fixed root state. With at least
three leaves and positive edge lengths, both comparisons are strict up to
their respective cutoffs (Corollary~\ref{cor:strict}). Section~\ref{sec:lean} explains how
the Lean proof starts from the Fitch set rule. Table~\ref{tab:status} and
Appendix~\ref{app:lean} distinguish the verified statements from the
calculations on paper.

\paragraph{What the thresholds mean.}
Both guarantees hold in a symmetric model for the four nucleotides, or for
five states if a gap is treated as a fifth, equally exchangeable state.
For $r=20$ and $r=61$, the alphabet sizes of amino acids and sense codons,
even a clock tree can violate both. The symmetry assumption matters for
these biological interpretations.

As the stem length grows, the accuracies of Fitch and of a single leaf both
approach the guessing probability $1/r$. Their absolute difference then
vanishes. Figure~\ref{fig:threshold} shows how much of the single leaf's
advantage over guessing is lost.

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{fig_threshold.pdf}
\caption{The failure region of \eqref{eq:lsz}. (a) On the clock tree $((x,y),z)$ with stem length $t_s$ from
the root to the cherry, cherry branches of length $t_c$ and outgroup branch of length $t_s+t_c$ (substitutions per site,
$t=-\frac{r-1}{r}\ln\lambda$), Fitch parsimony is less accurate than one taxon for $t_c>0$ to the right of each curve.
No region exists for $r\le8$. As $r\to\infty$ the boundary tends to $t_s=\ln4$. (b) The most negative relative
loss $(\RA_{\MP}-\RA(\{x\}))/(\RA(\{x\})-\frac1r)$ in the long-stem limit, for three taxa and for the
balanced four-taxon tree with identical cherries. Panel (b) samples the cherry-edge eigenvalue $b=\exp(-rt_c/(r-1))$ in increments of $1/20000$.}\label{fig:threshold}
\end{figure}

\section{Orbit coordinates for the Fitch dynamic program}\label{sec:orbit}

\subsection{Model}
A rooted binary tree carries on each edge $e$ an eigenvalue $\lambda_e=1-\frac{r}{r-1}p_e\in(0,1]$, where
$p_e<\frac{r-1}{r}$ is the substitution probability: the state is kept with probability
$(1+(r-1)\lambda_e)/r$ and changed to each particular other state with probability $(1-\lambda_e)/r$.
Write $\Lambda_x$ for the product of eigenvalues from the root to leaf $x$. Then
$\RA(\{x\})=\frac{1+(r-1)\Lambda_x}{r}$. The tree is \emph{ultrametric} when all $\Lambda_x$ coincide, with
common value $L$. Following \cite{HLS19} we fix the root state, call it $1$, and write $\RA_{\MP}(T)$ for the
probability that MP outputs $1$. Relabelling states leaves this conditional accuracy unchanged,
so it equals accuracy for a uniform root as in \cite{AIM}. Child states are independent
given the parent. The transition matrix is $U+\lambda_e(I-U)$ with $U$ the matrix
whose entries are $1/r$. Since $U^2=U$, products multiply the eigenvalues on $I-U$.
The unit-rate generator in \cite{AIM} is $-r(I-U)/(r-1)$. Its exponential at time $t$
gives precisely this matrix for $\lambda_e=\exp(-rt/(r-1))$. Thus all allowed edge
parameters correspond to finite nonnegative times, and common height $H$ gives
$L=\exp(-rH/(r-1))$. No limit theorem for Markov chains is needed.

\subsection{Size classes and orbit coordinates}
Let $F(v)$ be the true state at the root $v$ of a subtree $T$, and let
$\FS(v)$ be the Fitch set obtained from the observed leaf assignment $f$.
There are $2^r-1$ possible nonempty sets. Fix $F(v)=1$ and permute the other
$r-1$ states. Two sets can be carried into one another exactly when they
have the same size and agree on whether they contain $1$. These classes
are the \emph{orbits} of the permutations. There are just $2r-1$ of them,
since the full set always contains $1$.

Conditional on $F(v)=1$, write
\[ P_k(T)=\Pr\bigl(|\FS(v)|=k,\ 1\in\FS(v)\bigr),\qquad Q_k(T)=\Pr\bigl(|\FS(v)|=k,\ 1\notin\FS(v)\bigr). \]
We use the \emph{size mass} $M_k$ and the \emph{polarisation} $\Delta_k$,
\[ M_k=P_k+Q_k,\qquad \Delta_k=(r-k)P_k-kQ_k\qquad(1\le k\le r). \]
A uniformly random $k$-set contains $1$ with probability $k/r$. Thus
$\Delta_k/r=P_k-(k/r)M_k$ measures the excess mass of sets containing the
true state over this baseline. For example, a two-state set can be common
(large $M_2$) yet carry little information (small $\Delta_2$).
At a leaf the only set is the correct singleton, so $M=e_1$ and
$\Delta=(r-1)e_1$, where $e_1$ is the first coordinate vector.
Always $\Delta_r=0$ and $\sum_k M_k=1$.

\begin{lemma}[Uniformity within classes]\label{lem:uniform}
Conditional on $F(v)=1$, the Fitch rule assigns equal probability to all sets within each of the classes
$\{A:|A|=k,\ 1\in A\}$ and $\{A:|A|=k,\ 1\notin A\}$.
\end{lemma}
\begin{proof}
A permutation $\pi$ of the states that fixes $1$ preserves the model and commutes with the Fitch rule, so
$\FS(\pi\circ f)=\pi(\FS(f))$. Hence $\Pr(\FS=A\mid F(v)=1)=\Pr(\FS=\pi A\mid F(v)=1)$, and the
permutations fixing $1$ act transitively on each class.
\end{proof}

Moving from a child to its parent changes which state counts as correct.
It leaves the size of the set unchanged. The next lemma gives the exact
attenuation of the excess mass.

\begin{lemma}[Edges act diagonally]\label{lem:transport}
Let $(\tilde P,\tilde Q)$ be the class masses of the child's Fitch set conditional on the state of the parent,
across an edge of eigenvalue $\lambda$. With $\alpha=\frac{1+(r-1)\lambda}{r}$ and $\beta=\frac{1-\lambda}{r}$,
\[ \tilde P_k=(\alpha+(k-1)\beta)P_k+k\beta\,Q_k,\qquad \tilde Q_k=(r-k)\beta\,P_k+(\alpha+(r-k-1)\beta)Q_k. \]
Consequently $\tilde M_k=M_k$ and $\tilde\Delta_k=\lambda\,\Delta_k$.
\end{lemma}
\begin{proof}
For $1\le k<r$, a given set containing the parent state has probability
\[
  \frac{(\alpha+(k-1)\beta)P_k}{\binom{r-1}{k-1}}
  +\frac{(r-k)\beta Q_k}{\binom{r-1}{k}} .
\]
Indeed the child state lies either inside or outside the set. Lemma~\ref{lem:uniform}
gives the two denominators. Multiply by $\binom{r-1}{k-1}$ to get $\tilde P_k$.
The size law is independent of the child state, hence $\tilde Q_k=M_k-\tilde P_k$.
At $k=r$ we have $Q_r=\tilde Q_r=0$. Substitution gives the diagonal action.
\end{proof}

\begin{lemma}[Accuracy]\label{lem:acc}
$\RA_{\MP}(T)=\sum_kP_k/k=\frac1r+\frac1r\sum_k\Delta_k/k$. We write
$s(T)=\frac1{r-1}\sum_{k}\Delta_k/k$, so that $\RA_{\MP}=\frac1r+\frac{r-1}{r}s(T)$. A single leaf at
eigenvalue $\Lambda$ has $s=\Lambda$.
\end{lemma}
\begin{proof}
A set of size $k$ contributes $1/k$ to the conditional success probability
if it contains the true state, and zero otherwise. Sum over sizes and use
$P_k=(kM_k+\Delta_k)/r$ and $\sum_k M_k=1$.
\end{proof}

The score $s(T)=(\RA_{\MP}(T)-1/r)/(1-1/r)$ measures accuracy above chance
on a scale where guessing scores zero and perfect reconstruction scores one.
On this scale the single-leaf score is simply the product of the edge
eigenvalues along its path.

A leaf $x$ at depth $d(x)$ is reached by $d(x)$ fair choices, hence with
probability $2^{-d(x)}$. Averaging its score $\Lambda_x$ gives the coin-toss
score \cite[Thm.~2]{HLS19}
\[
 s_\varphi(T)=\sum_x2^{-d(x)}\Lambda_x
 =\tfrac12\bigl(\lambda_1s_\varphi(T_1)+\lambda_2s_\varphi(T_2)\bigr),
\]
where $\lambda_i$ labels the edge to child subtree $T_i$ in the second
equality. Thus $\RA_\varphi=1/r+(r-1)s_\varphi/r$. On a clock,
$s_\varphi=L$ and \eqref{eq:lsz} becomes $s(T)\ge L$.

\subsection{The merge}
Let the root $v$ have subtrees $T_1,T_2$ on edges $\lambda_1,\lambda_2$. Conditional on $F(v)=1$ the two
child sets $A,B$ are independent. Within each class all sets are equally likely.
Fix feasible classes of sizes $k,j$, and let $i,h$ indicate membership of
state $1$ in $A,B$, respectively. Of the $r-1$ other letters, $k-i$ lie
in $A$. Choosing the $j-h$ other letters of $B$ uniformly gives
\[
 \Pr\bigl(|(A\cap B)\setminus\{1\}|=m\mid k,j,i,h\bigr)
 =\frac{\binom{k-i}{m}\binom{r-1-k+i}{j-h-m}}{\binom{r-1}{j-h}},
\]
where an out-of-range binomial coefficient in the numerator is zero.
The intersection has size $m+ih$. If this is positive, the output is
the intersection and its membership indicator is $ih$. Otherwise the
output is the disjoint union, of size $k+j$ and indicator $i+h$.
Weighting each case by the two child class masses and summing over
inputs that give the same output class determines the recursion,
including the case in which one input is the whole alphabet.

Each child law decomposes as a
\emph{neutral} part ($P_k=kM_k/r$, $Q_k=(r-k)M_k/r$) plus a \emph{polarised} part ($P_k=\Delta_k/r$,
$Q_k=-\Delta_k/r$).

\begin{proposition}[Exact bilinear split]\label{prop:split}
With $y_i=\lambda_i\Delta(T_i)$, the root of $T$ satisfies
\begin{align*}
\Delta^{\rm out}&=D_1(y_1,M_2)+D_1(y_2,M_1)+D_2(y_1,y_2),\\
M^{\rm out}&=N(M_1,M_2)+E(y_1,y_2),
\end{align*}
for explicit rational bilinear maps $D_1,D_2,N,E$, and $\sum_kM^{\rm out}_k=(\sum M_1)(\sum M_2)$. In
particular
\[ s(T)=\frac{1}{r-1}\Bigl(\sum_ky_{1,k}\,c_k(M_2)+\sum_ky_{2,k}\,c_k(M_1)\Bigr)+y_1^{\top}\Gamma\,y_2,
\qquad c_k(N)=\sum_jN_jW[k,j]. \]
Since $y_{i,r}=\lambda_i\Delta_r(T_i)=0$, the response $W[k,j]$ has
$1\le k<r$ and $1\le j\le r$. We define $W[k,j]=e_{\rm in}(k,j)-e_{\rm out}(k,j)$, where $e_{\rm in/out}(k,j)$ is the expected value of
$\mathbf 1\{1\in C\}/|C|$ for $C=A\odot B$ with $|A|=k$, $A\ni1$ (resp.\ $A\not\ni1$), and $B$ a uniform
$j$-set drawn independently of $A$. The $(r-1)\times(r-1)$ matrix
$\Gamma=(\Gamma_{kj})_{1\le k,j<r}$ gives the interaction between the two
polarised parts.
\end{proposition}
\begin{proof}
Two neutral sets are uniform within their sizes and independent of the root state, so their merge also has $\Delta^{\rm out}=0$. If $A$ is neutral, the size of $A\odot B$ does not depend on whether $B$ contains $1$,
so the cross parts do not change $M$. Expanding the bilinear merge over the four parts gives the formulas,
and Lemma~\ref{lem:acc} gives $s(T)$.
\end{proof}

To compare this expression with a fair coin, we need to know how much of
each child's signal survives the merge and whether the interaction can
reduce the score. The quantities to check are $kW[k,j]$ and $\Gamma_{kj}$.

\paragraph{The response and interaction coefficients.}
For independent uniformly random sets $A,B$ of sizes $k,j$, write
$q=\binom{r-k}{j}/\binom rj$ for the probability of disjointness.
If $1\in A$, then conditional on a nonempty intersection a uniform output is
uniform on $A$ after averaging over $B$. In the disjoint case the probability of
outputting $1$ is $1/(k+j)$. Thus $e_{\rm in}=(1-q)/k+q/(k+j)$. Since
an unconditioned uniform pair of sets selects each letter with probability
$1/r$, conditioning on whether $1\in A$ gives
$(k/r)e_{\rm in}+(1-k/r)e_{\rm out}=1/r$. Solving for the difference gives
\begin{equation}\label{eq:W1}
 kW[k,j]=1-\frac{rjq}{(k+j)(r-k)},\qquad
 \tfrac12-W[1,2]=\frac{r-5}{6(r-1)} .
\end{equation}

For $k,j<r$ let $X_A=r\mathbf1_{\{1\in A\}}-k$ and $X_B=r\mathbf1_{\{1\in B\}}-j$.
A class law of mass $M_k$ and polarisation $y_k$ has density
$M_k+y_kX_A/(k(r-k))$ relative to uniform $k$-sets, by the formulas for $P_k,Q_k$.
Let $Z$ be a uniform member of $A\odot B$. In the interaction coefficient for
accuracy, average $\mathbf1_{\{Z=1\}}X_AX_B$ under the two uniform laws. Each possible choice of the distinguished letter gives the same expectation.
Average over all $r$ choices. For a fixed outcome, the indicator vanishes
for every letter except $Z$. Hence
\[
 \mathbb E[\mathbf1_{\{Z=1\}}X_AX_B]=
 \frac1r\mathbb E[(r\mathbf1_{\{Z\in A\}}-k)(r\mathbf1_{\{Z\in B\}}-j)].
\]
The product is $(r-k)(r-j)$ when the sets meet. When disjoint its average is
$-kj(2r-k-j)/(k+j)$ by conditioning on which set supplies $Z$. Dividing by
$k(r-k)j(r-j)$ and converting accuracy to $s$ therefore gives
\[
 \Gamma_{kj}=\frac1{(r-1)kj}\left(1-
 \frac{qr}{(r-k)(r-j)}\left(r-\frac{k^2+j^2}{k+j}\right)\right)\ge0.
\]
To bound $q$, first draw one member of $B$ outside $A$. The remaining
$j-1$ draws must miss all $k$ members of $A$, so in particular they must
miss any one of them. Thus
\[
 q=\frac{r-k}{r}\frac{\binom{r-1-k}{j-1}}{\binom{r-1}{j-1}}
 \le\frac{r-k}{r}\frac{\binom{r-2}{j-1}}{\binom{r-1}{j-1}}
 =\frac{(r-k)(r-j)}{r(r-1)}.
\]
For $j=1$ there are no further draws and equality holds.
Together with $(k^2+j^2)/(k+j)\ge1$, this gives $\Gamma_{kj}\ge0$.

\paragraph{Sign of the child signals.}
Every subtree also satisfies $\Delta_k\ge0$, hence $y_{i,k}\ge0$.
For $k<r$, Herbst, Li and Steel \cite[Theorem~5]{HLS19} compare the
probabilities of individual $k$-sets containing and omitting the true
state. Multiplying their nonnegative difference by
$(r-k)\binom{r-1}{k-1}=k\binom{r-1}{k}$ gives $\Delta_k$. At $k=r$ it is zero.

\section{The coin-toss comparison: proof of Theorem A}\label{sec:hls}

If we chose one child's Fitch prediction by a fair coin, its size-$k$
signal $y_{i,k}$ would contribute $y_{i,k}/(2k(r-1))$ to the parent's
score. In Proposition~\ref{prop:split} the corresponding linear term is
$y_{i,k}c_k(M)/(r-1)$, where $M$ is the other child's size law.
Since $c_k(M)$ averages $W[k,j]$ over $j$, it suffices to compare
$kW[k,j]$ with $1/2$.

\begin{lemma}\label{lem:table}
For $r\le5$, $k\,W[k,j]\ge\frac12$ for all $1\le k<r$ and $1\le j\le r$, with equality only at $(1,1)$ and,
when $r=5$, at $(1,2)$. Also $2W[2,j]\ge\frac23$ for $3\le r\le5$ (used for strictness in Corollary~\ref{cor:strict}). For $r\ge6$, $W[1,2]<\frac12$.
\end{lemma}
\begin{proof}
The factor $r q/(r-k)$ is the probability that $j-1$ further draws miss
a fixed set of $k$ marked elements among $r-1$ elements, after accounting for the
first draw outside a $k$-set. More precisely it is
$\binom{r-1-k}{j-1}/\binom{r-1}{j-1}$, with $k$ marked elements still to avoid.
This probability increases weakly with $r$, by coupling the samples using a random order
and adding an unmarked element. Thus $kW[k,j]$ is bounded below by its value at $r=5$
for common indices. By \eqref{eq:W1}, at $r=5$ its rows are
\[
\begin{pmatrix}
1/2&1/2&5/8&4/5&1\\
2/3&3/4&9/10&1&1\\
3/4&9/10&1&1&1\\
4/5&1&1&1&1
\end{pmatrix}.
\]
The remaining assertions follow from \eqref{eq:W1}.
\end{proof}

\begin{proof}[Proof of Theorem A]
Let $r\le5$. In Proposition~\ref{prop:split}, $y_i\ge0$ and $\Gamma\ge0$, and Lemma~\ref{lem:table}
gives $c_k(N)\ge\frac1{2k}$ for every probability vector $N$. Hence
\[ s(T)\ \ge\ \frac1{r-1}\sum_i\sum_k\frac{\lambda_i\Delta_k(T_i)}{2k}=\frac12\bigl(\lambda_1s(T_1)+\lambda_2s(T_2)\bigr). \]
Since $s_\varphi$ satisfies the same recursion with equality and leaves agree, induction gives
$s(T)\ge s_\varphi(T)$, i.e.\ $\RA_{\MP}\ge\RA_\varphi$.

To see how the comparison can fail, return to the three-leaf tree.
For the next calculation $x,y,z$ denote the eigenvalues on the edges to
the three leaves, and $u$ the stem eigenvalue. At the cherry the leaves agree with probability
$M_1=(1+(r-1)xy)/r$ and disagree with probability $M_2=1-M_1$.
Both match their parent with probability
$P_1=(1+(r-1)x)(1+(r-1)y)/r^2$, giving $\Delta_1=rP_1-M_1$.
If we stopped at the cherry and broke ties uniformly, the score would
be $(x+y)/2$. Equating this with $(\Delta_1+\Delta_2/2)/(r-1)$
by Lemma~\ref{lem:acc} gives
\begin{align*}
 \Delta_1&=\tfrac{r-1}r(x+y+(r-2)xy),\\
 \Delta_2&=\tfrac{(r-1)(r-2)}r(x+y-2xy).
\end{align*}
The cherry passes its set to the root without breaking ties.
Across the stem the two polarisations become $u\Delta_1$ and $u\Delta_2$.
For $r\ge3$, use $W[2,1]=1/3$, $\Gamma_{11}=0$ and
$\Gamma_{21}=1/(3(r-1)^2)$. The excess $s(T)-s_\varphi(T)$ is the sum
\[
 \frac{u\Delta_2}{12(r-1)}
 +zM_2\bigl(W[1,2]-\tfrac12\bigr)
 +\frac{zu\Delta_2}{3(r-1)} .
\]
For $r=2$, only the middle term survives because $\Delta_2=0$. Substitution gives
\begin{equation}\label{eq:T3}
6r\,\bigl(s(T)-s_\varphi(T)\bigr)=(r-2)\,u\,(x+y-2xy)\bigl(\tfrac12+2z\bigr)-(r-5)\,z\,(1-xy).
\end{equation}
The first term on the right rewards information in the cherry's two-state
sets. The second accounts for their effect on the outgroup. For $r\ge6$
we can make the first term small while keeping the second negative by taking
$x$ and $y$ close to zero and $z=1$.
At $x=y=1/100$ and $u=z=1$ the right side equals
$(49005-9504r)/10000$, negative for every $r\ge6$. At $r=6$, $\RA_{\MP}=\frac{9103}{16000}<\frac{47}{80}=\RA_\varphi$.
\end{proof}

\begin{remark}[Why six]
Suppose the outgroup always reports the true state. Its sister clade
carries no information about the root and returns a uniformly random
$K$-set under Fitch and a uniform state under the coin toss.
With probability $K/r$ the set contains the true state, so the intersection
selects it. Otherwise the union gives it probability $1/(K+1)$.
Subtracting the coin-toss accuracy gives
\[
 \frac{K}{r}+\Bigl(1-\frac{K}{r}\Bigr)\frac1{K+1}
 -\frac12\Bigl(1+\frac1r\Bigr)=\frac{(K-1)(2K+1-r)}{2r(K+1)}.
\]
For $K>1$ this is negative exactly when $r>2K+1$. The first loss occurs
at $r=6$ with $K=2$, the set size of a disagreeing cherry.
Independence here describes the limit as the stem eigenvalue tends to zero.
\end{remark}

\section{Counterexamples on clock trees for \texorpdfstring{$r\ge9$}{r >= 9}}\label{sec:neg}

\begin{theorem}\label{thm:neg}
Let $T=((x,y),z)$ be ultrametric, with eigenvalue $a$ from the root to the cherry, $b$ on each cherry edge,
and $ab$ on the outgroup edge. Then $L=ab$ and
\[ s(T)-L=\frac{a\,b\,(1-b)\,\bigl[\,3-b(r-5)+4ab(r-2)\,\bigr]}{6r}. \]
At $b=1$ equality holds. Strict failure occurs precisely when
\[
 r\ge9,\qquad \frac3{r-5}<b<1,\qquad 0<a<a^*(b,r):=\frac{b(r-5)-3}{4b(r-2)} .
\]
For $a=\frac1{100}$ and $b=\frac9{10}$ the bracket equals
$7.428-0.864\,r<0$ for every $r\ge9$. At $r=9$, $\RA_{\MP}=\frac{669971}{5625000}<\frac{134}{1125}=\RA(\{x\})$
for each of the three leaves.
\end{theorem}
\begin{proof}
Substitute $x=y=b$, $u=a$, $z=ab$ into \eqref{eq:T3}. The factor $ab(1-b)$ separates. If $r\le8$ and $b<1$, the bracket is at least $3-3b>0$.
For larger $r$ and $b<1$, solving the strict sign condition gives the stated interval.
\end{proof}

\paragraph{Why short cherry edges?}
The clock forces $z=ab$. Making the cherry noisy by taking $b$ small now
weakens the outgroup too. Instead let the stem be long ($a$ small).
The bracket in Theorem~\ref{thm:neg} then approaches
\[
 3-b(r-5)=(r-2)-(1+b)(r-5).
\]
In \eqref{eq:T3} the cherry's contribution contains $1-b$, whereas the
outgroup loss contains $1-b^2=(1-b)(1+b)$. After cancelling the common
factor, the relative weight $1+b$ approaches two as $b$ approaches one.
The bracket therefore tends to $8-r$, which is negative for $r\ge9$.
At $b=1$ itself the sister leaves always agree, so the factor $1-b$ makes
the gap zero. Rare disagreements suffice for a loss, even though the loss
vanishes as the cherry edges shrink to zero length. The example in
Theorem~\ref{thm:neg} uses strictly positive finite lengths.

\paragraph{Magnitudes.} In the long-stem limit $a\to0$ the relative loss $(s-L)/L$ tends to
$(1-b)(3-b(r-5))/(6r)$, minimised at $b=\frac{r-2}{2(r-5)}$ (for $r\ge9$). The minima are $-0.12\%$, $-2.0\%$
and $-3.4\%$ at $r=9,20,61$, with limit $-1/24$. For the balanced four-leaf clock tree in Figure~\ref{fig:threshold}b, with two identical cherries of edge eigenvalue $b$ on stems of eigenvalue $a$,
the interaction term is $O(a^2)$, so dividing by $L=ab$ leaves only the two
linear responses. Substituting $x=y=b$ in the cherry formulas above and using
$2\sum_{k,j\le2}\Delta_k M_j W[k,j]/((r-1)b)-1$ for the limiting relative gap
($r\ge3$) gives
\[ \frac{s-L}{L}\ \longrightarrow\ \frac{(b-1)\bigl(2b^2(r-2)+br^2-5br-5r+4\bigr)}{3r^2}, \]
with minima $-0.13\%$, $-3.3\%$, $-6.5\%$ at $r=9,20,61$ and limit $-1/12$. At $b=1$ the second factor equals $r(r-8)$. Since $b-1<0$ just below
one, the limiting gap there is negative for $r\ge9$. At $r=8$ the whole expression is $(1-b)^2(b+3)/16\ge0$. The quoted percentages are rounded numerical values, not bounds over all trees.
At $b=0.9$, the critical stem lengths for $r=9,20,61$ are approximately
$3.322$, $1.729$ and $1.475$ substitutions per site, respectively
(Figure~\ref{fig:threshold}a).

\section{Proof of Theorem B for \texorpdfstring{$r\le8$}{r <= 8}}\label{sec:pos}

\subsection{Normalised induction}
Theorem~\ref{thm:neg} rules out a loss on three leaves for $r\le8$.
For larger trees we compare the two children on the same scale by
dividing each child's signal by its single-leaf benchmark.

For a subtree $T_i$ with common path product $L_i$ put $\psi_i=\Delta(T_i)/((r-1)L_i)$. Then $s(T_i)/L_i=\sum_k
\psi_{i,k}/k$. At a merge with root eigenvalue $L=\lambda_iL_i$ write $\ell=(r-1)L\in(0,r-1]$, so that
$y_i=\lambda_i\Delta(T_i)=\ell\,\psi_i$. Every subtree satisfies the \emph{base constraints}
\[ M_j\ge0,\qquad 0\le y_k\le(r-k)M_k\quad(\text{that is, }\Delta\ge0,\ Q\ge0,\ \lambda\le1), \]
and we wish to propagate the Herbst--Fischer single-leaf bound (HF)
\[ \mathrm{HF}:\qquad \sum_k\frac{y_k}{k}\ \ge\ \ell\sum_jM_j\qquad\Bigl(\iff s(T_i)\ge L_i\Bigr). \]
For $r\le5$ the one-step inequality in Theorem~A suffices. For $r\ge6$ the
base constraints and HF alone allow the following pair of identical inputs,
with $0<L<1$. Take
\[
 M_1=L,\qquad M_2=1-L,\qquad M_j=0\ (j>2),\qquad \psi=e_1 .
\]
In this hypothetical law, every singleton is correct and every two-state
set is as uninformative as a uniform pair. All the signal is concentrated
in the singletons. The singleton upper bound and HF both hold with equality.
Yet $\Gamma_{11}=0$ and \eqref{eq:W1} give
\[
 s(T)/L=2c_1(M)=L+2(1-L)W[1,2]<1 .
\]
This is a counterexample to the proposed induction step. To prove the
theorem for $r=6,7,8$ we show that no actual subtree can supply these inputs.
The extra inequalities below relate the frequency of ambiguous sets to
the information the subtree retains.

\begin{definition}[Invariants]\label{def:inv}
Let $\delta_j=\max(\frac12-W[1,j],0)$. For $r=6,7$ let
\[ \mathrm{Inv}:\qquad \Bigl(\tfrac12-\delta_2\Bigr)\Bigl(\frac{s}{L}-1\Bigr)+\sum_{k=2}^{r-1}\varepsilon_k\psi_k\ \ge\ \delta_2M_2,
\qquad \varepsilon_k=\min_j\Bigl(W[k,j]-\frac1{2k}\Bigr), \]
with $\delta_2=\frac1{30}$ ($r=6$) and $\frac1{18}$ ($r=7$). For $r=8$ let
\[ \mathrm{Inv}:\qquad \Bigl(\tfrac12-\delta_2-\delta_3\Bigr)\Bigl(\frac{s}{L}-1\Bigr)+\sum_{k=2}^{r-1}\varepsilon_k\psi_k\ \ge\ \delta_2M_2+\delta_3M_3,
\qquad \varepsilon_k=W[k,1]-\frac1{2k}=\frac{k-1}{2k(k+1)}, \]
with $\delta_2=\frac1{14}$ and $\delta_3=\frac1{28}$. Each is a linear inequality $a\cdot\psi\ge c_0+b\cdot M$ (coefficients in
Appendix~\ref{app:inv}). In the variables $y$ it reads $a\cdot y\ge\ell\,(c_0\sum_jM_j+b\cdot M)$. Leaves satisfy
it with equality.
\end{definition}

\subsection{Why the threshold is eight}
The right side of each invariant measures how much a subtree's ambiguous
sets can reduce the contribution of a singleton from the other child.
The left side measures two possible offsets, the subtree's advantage over
a single leaf and the signal in its own nonsingleton sets. By
\eqref{eq:W1} a singleton-polarised subtree loses $\delta_2$ per unit of its partner's size-2 mass against
the coin-toss benchmark. In the other direction, a size-2 set earns
$W[2,1]-\frac14=\frac1{12}$ per unit of size-2 polarisation against a singleton partner. For $6\le r\le8$ and a cherry with equal edge eigenvalues $b>0$,
\[ \frac1{12}\,\psi_2-\delta_2M_2=\frac{(1-b)\bigl(3-(r-5)b\bigr)}{6r}, \]
whose right side extends to $b=0$. Among $r\ge6$, this polynomial is
nonnegative throughout $[0,1]$ exactly when $r\le8$. This is the same factor as in
Theorem~\ref{thm:neg}. At $r=8$ the rate earned against partners that themselves have size-2 sets drops to
$\frac1{14}$, which is why $\mathrm{Inv}$ for $r=8$ prices polarisation at the singleton-partner rate and
also charges $M_3$. The cherry calculation explains the cutoff. We still need to show that
the inequalities survive every possible merge.

\subsection{Certificates}
Collect each child's constraints into a list $C^{(i)}_1,\dots$: the base constraints, HF, and (for $r\ge6$)
Inv. All are linear in the child's variables $(M_i,y_i)$ with coefficients affine in $\ell$. The parent's
\emph{targets} are HF, Inv, $\Delta_k\ge0$, $(r-k)M_k-\Delta_k\ge0$ and $M_j\ge0$. Use $1\le k<r$ and $1\le j\le r$. Thus
by Proposition~\ref{prop:split} each is a polynomial that is bilinear in the two children.

\begin{theorem}\label{thm:cert}
For $r\in\{2,\dots,8\}$ and each target $t$ there are nonnegative rationals $\lambda_{pq},\mu_{pq},\nu_{pq}$
such that, identically in $(M_1,y_1,M_2,y_2,\ell)$,
\[ \mathrm{target}_t=\sum_{p,q}\bigl(\lambda_{pq}+\mu_{pq}\,\ell+\nu_{pq}\,(r-1-\ell)\bigr)\,
C^{(1)}_pC^{(2)}_q . \]
\end{theorem}
\begin{proof}
For each alphabet size the accompanying certificates give the products explicitly.
For example, write $H_i$ for the left side of HF minus its right side for child $i$.
At $r=2$ the HF target equals
\[
 \tfrac12\bigl((M_{1,1}+M_{1,2})H_2+H_1(M_{2,1}+M_{2,2})
     +M_{1,2}y_{2,1}+y_{1,1}M_{2,2}\bigr).
\]
For $r\le5$ the certificates in the library prove the stronger coin comparison
at each merge. Put $S_i=\sum_j M_{i,j}$ and $Y_i=\sum_k y_{i,k}/k$, so
$H_i=Y_i-\ell S_i$. Subtracting $(Y_1 S_2+Y_2 S_1)/2$ from the output
$\sum_k\Delta^{\rm out}_k/k$ gives the coin target. Add
$(H_1 S_2+H_2 S_1)/2$ to obtain the HF target in the stated form.
For the remaining identities the check expands each target and each listed
product and equates coefficients of like monomials. Table~\ref{tab:cert} records the number of products.
Linear programming identified candidate products. The proof checks the
resulting identities using exact rational coefficients.
\end{proof}

\begin{proof}[Proof of Theorem B for $r\le8$]
Leaves satisfy all constraints. Write $\ell_i=(r-1)L_i$. Along child
edge $i$ we have $y_i=\lambda_i\Delta(T_i)$ and $\ell=\lambda_i\ell_i$.
Multiplying the child's inequalities $\Delta_k\ge0$, HF and, where needed,
Inv by $\lambda_i$ gives the transported inequalities. The size law is
unchanged, and $\lambda_i\le1$ gives
$y_{i,k}\le\Delta_k(T_i)\le(r-k)M_{i,k}$.
Theorem~\ref{thm:cert} gives each parent
target for every $\ell\in(0,r-1]$, since every product $C^{(1)}_pC^{(2)}_q$ is nonnegative, as are $\ell$ and
$r-1-\ell$. Also $\sum_jM^{\rm out}_j=1$. By induction the root satisfies HF, which is $s(T)\ge L$, i.e.\
\eqref{eq:lsz}.
\end{proof}

\begin{table}[ht]\centering
\begin{tabular}{lrrrl}\toprule
$r$ & comparison & invariant step & $\Delta,Q,M$ steps & invariant\\\midrule
2, 3, 4, 5 & 2, 13, 30, 51 & --- & 3--48 & none\\
6 & 222 & 240 & 14--140 & Definition~\ref{def:inv}\\
7 & 294 & 332 & 16--196 & Definition~\ref{def:inv}\\
8 & 388 & 436 & 18--260 & Definition~\ref{def:inv}\\\bottomrule
\end{tabular}
\caption{Products in the certificates of Theorem~\ref{thm:cert}. The comparison column
counts the coin target through five states and the HF target thereafter.
The fourth column gives the smallest and largest counts across individual
$\Delta_k,Q_k,M_j$ bounds. Terms weighted by $1$, $\ell$ and $r-1-\ell$
count separately even for the same pair of child constraints.}\label{tab:cert}
\end{table}

\subsection{When do additional leaves help?}
The certificates bound the gain from below by a sum of nonnegative terms.
To prove a strict gain, we need to find one term that cannot vanish.

\begin{corollary}[Strictness up to both thresholds]\label{cor:strict}
Let $T$ have at least three leaves and all edge eigenvalues in $(0,1)$.
For $2\le r\le5$, $\RA_{\MP}(T)>\RA_\varphi(T)$.
For $2\le r\le8$, if $T$ satisfies the molecular clock, then
$\RA_{\MP}(T)$ exceeds the accuracy of every single leaf.
\end{corollary}
\begin{proof}
First suppose $r\le5$. On a clock the two benchmarks agree, so it
suffices to prove the coin comparison.
Let $v$ be a lowest vertex with at least three leaves below it. One child subtree $T_1$ of $v$ is a cherry and
the other, $T_2$, is a leaf or a cherry. A leaf has $\Delta_1=r-1$. For a cherry with edge eigenvalues
$\lambda_a,\lambda_b\in(0,1)$, a direct computation gives
\begin{gather*} M_2=\tfrac{r-1}{r}(1-\lambda_a\lambda_b),\qquad
\Delta_1=\tfrac{r-1}{r}\bigl(\lambda_a+\lambda_b+(r-2)\lambda_a\lambda_b\bigr),\\
\Delta_2=\tfrac{(r-1)(r-2)}{r}\bigl(\lambda_a(1-\lambda_b)+\lambda_b(1-\lambda_a)\bigr). \end{gather*}
In the proof of Theorem~A every term of $s(T_v)-\frac12(\lambda_1s(T_1)+\lambda_2s(T_2))$ is nonnegative,
so this difference is at least any single term. For $r=2$ take the term
$\frac{1}{r-1}y_{2,1}\bigl(c_1(M(T_1))-\frac12\bigr)=y_{2,1}M_2(T_1)/2>0$, using $W[1,2]=1$. For $3\le r\le5$
take $\frac1{r-1}y_{1,2}\bigl(c_2(M(T_2))-\frac14\bigr)\ge y_{1,2}/(12(r-1))>0$, using Lemma~\ref{lem:table}
and $y_{1,2}=\lambda_1\Delta_2(T_1)>0$. Hence $s(T_v)>s_\varphi(T_v)$. Every ancestor $w$ of $v$ satisfies
$s(T_w)\ge\frac12(\lambda s(T')+\lambda's(T''))$, where $T'$ contains $v$, $\lambda>0$ and
$s(T'')\ge s_\varphi(T'')$, so the strict inequality propagates to the root.

Now suppose $r=6,7,8$ and the tree satisfies the clock. The key is that
a cherry can pass a positive size-two contrast to its parent. To follow
this contrast up the tree, put $B_{i,1}=(r-1)M_{i,1}-y_{i,1}$.
When each child's masses sum to one, the certificates of
Theorem~\ref{thm:cert} give three lower bounds.
\begin{align*}
 \Delta^{\rm out}_1 &\ge \frac{y_{1,1}y_{2,1}}{r-1},&
 \Delta^{\rm out}_2 &\ge \frac{(r-2)y_{1,1}B_{2,1}}{r(r-1)},\\
 \sum_k\frac{\Delta^{\rm out}_k}{k}-\ell
 &\ge \frac{y_{1,2}y_{2,1}+y_{1,1}y_{2,2}}{3(r-1)}.
\end{align*}
For each displayed product, combine the terms weighted by $\ell$ and
$r-1-\ell$ and discard the remaining nonnegative terms. The declarations
\texttt{lower\_d1}, \texttt{lower\_d2} and \texttt{lower\_hf} give the
exact expansions for each $r$.

Starting from $\Delta_1=r-1$ at a leaf, the first bound gives
$\Delta_1>0$ at every vertex since transport multiplies it by $\lambda_i>0$.
The bound $(r-1)M_{i,1}\ge\Delta_1(T_i)$ before transport now gives
$B_{i,1}\ge(1-\lambda_i)\Delta_1(T_i)>0$. The second bound therefore gives
$\Delta_2>0$ at every internal vertex. At least one child of the root is
internal, so the last bound has a positive right side. This proves $s(T)>L$.
\end{proof}

\begin{remark}[Equality]
With two leaves, Fitch chooses uniformly between the two observed states
when they differ and returns their common state otherwise. Its accuracy
therefore equals that of coin tossing and, on a clock, that of either leaf.
If all edge lengths are zero, all three methods are perfect on trees of any size.
\end{remark}

\section{Formal verification}\label{sec:lean}

The Lean~4.35 proof uses Mathlib and real edge eigenvalues. Its starting
point is \texttt{law}, the conditional expectation of a function of the
Fitch set. At a leaf it evaluates the function on a singleton. At a merge
it averages over the two child states and their sets. The function used
for \texttt{accuracy} assigns a set of size $k$ the value $1/k$ if it
contains the true state and zero otherwise. For the positive results we
must recover this expectation from the orbit coordinates on every tree.
For the counterexamples we can evaluate it directly on three leaves.

\paragraph{Counting the merge.}
The library counts in the reverse direction from Section~\ref{sec:orbit}.
Fix an output set $S$ and mark the true state. For an intersection output, letters
in $S$ must occur in both inputs. Each other letter can occur in neither, left
only or right only. For a disjoint union, each letter in $S$ goes to exactly one
side, and no other letter may occur. Empty input sets have zero weight.
These rules enumerate each ordered pair exactly once for nonempty $S$.
Separate the marked letter first and group the remaining choices by input sizes.
The result is the output probability per set. The identity
\[
 \Pr(\FS=A)=
 \frac1{\binom rk}
 \begin{cases}
 M_k+\Delta_k/k,& 1\in A,\\
 M_k-\Delta_k/(r-k),& 1\notin A
 \end{cases}
 \qquad(1\le |A|=k<r)
\]
converts between representations. At $k=r$ there is just one set with mass $M_r$.
This reduces the all-tree identification to local polynomial identities for
each feasible size and membership indicator, together with transport and
the leaf case.

\paragraph{Scope of the certificate check.}
The \texttt{HFOrbitR} modules prove the inequalities for arbitrary inputs
satisfying the child constraints. The rational multipliers and polynomial
checks appear in the proofs. For the smaller alphabets the library verifies
the merge inequalities directly, without assuming the response formulas
of Section~\ref{sec:orbit}.

\paragraph{Three leaves.}
A second calculation gives a direct check of \eqref{eq:T3}. Let $i,j$ be the
cherry states, $k$ the outgroup state and $H(s)=\mathbf1_{\{s=1\}}$ the indicator that $s$ is the true root state. For a fixed realization, the success probability is
\begin{align*}
 &\frac{H(i)+H(j)+H(k)}3+\mathbf1_{\{i=j\}}\frac{H(k)-H(i)}6\\
 &\qquad+\mathbf1_{\{i=k\}}\frac{H(i)-H(j)}3
          +\mathbf1_{\{j=k\}}\frac{H(j)-H(i)}3 .
\end{align*}
The corrections vanish when the letters are all distinct or all equal.
If $i=j\ne k$, the cherry passes $\{i\}$ to the root. Its union with
$\{k\}$ gives a tie at the root, so the first correction changes the
average to $(H(i)+H(k))/2$. If $i=k\ne j$ or $j=k\ne i$, the intersection
selects the repeated letter with certainty. Averaging conditional
on the cherry parent state and then over the stem gives the gap in accuracy
units, namely the right side of \eqref{eq:T3} times $(r-1)/(6r^2)$.

\begin{table}[ht]\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{5.4cm}}\toprule
Result & Status & Domain\\\midrule
Lemma~\ref{lem:uniform} & Lean library & All alphabet sizes\\
Proposition~\ref{prop:split} & Paper derivation & Coefficient algebra checked in Lean\\
Theorem~A, $2\le r\le5$ & Lean statement & All valid trees\\
Theorem~A, $r\ge6$ & Lean statement & Three-leaf witness\\
Theorem~B, $2\le r\le8$ & Lean statement & All valid clock trees\\
Theorem~\ref{thm:neg} & Lean library & Clock sign interval and witness\\
Theorem~\ref{thm:cert} & Exact certificates in Lean & Real merge inputs\\
Corollary~\ref{cor:strict} & Lean statements & Interior edges, at least three leaves\\
Figure~\ref{fig:threshold} & Numerical illustration & Three and four leaves\\\bottomrule
\end{tabular}
\caption{Scope of the results. The two classifications concern the literal set rule.}\label{tab:status}
\end{table}

\section{Discussion}

Equation~\eqref{eq:T3} gives both cutoffs on the same three-leaf tree $((x,y),z)$.
Without a clock, a noisy cherry can compete with a perfectly informative
outgroup. With a clock, short cherry edges and a long stem suffice for a loss at $r=9$. Proving the guarantees below the cutoffs requires controlling
what every larger subtree can pass to its parent.

Theorem~B concerns the symmetric model on $r$ states. Recoding amino acids
into six or eight classes \cite{SuskoRoger07} does not, in general, produce
a symmetric process on those classes. The theorem therefore gives no
automatic guarantee for recoded data.

For $r=6,7,8$, the obstruction to induction was a law that satisfied the
proposed bounds but could never arise on a tree. The additional linear
inequalities exclude it, and products of child constraints \cite{SA90}
prove that these inequalities persist. Can one explain their preservation
without the certificates? Such a proof might also clarify when equality
is possible.

\appendix
\section{Invariant coefficients}\label{app:inv}
\begin{table}[ht]\centering\small
\begin{tabular}{llll}\toprule
$r$ & $a_1=c_0$ & $(a_2,\dots,a_{r-1})$ & $b\cdot M$\\\midrule
6 & $7/15$ & $19/60,\ 43/180,\ 23/120,\ 4/25$ & $M_2/30$\\
7 & $4/9$ & $11/36,\ 25/108,\ 67/360,\ 7/45,\ 101/756$ & $M_2/18$\\
8 & $11/28$ & $47/168,\ 3/14,\ 97/560,\ 61/420,\ 1/8,\ 43/392$ & $M_2/14+M_3/28$\\\bottomrule
\end{tabular}
\caption{The invariants of Definition~\ref{def:inv} in the form $a\cdot\psi\ge c_0+b\cdot M$.}
\end{table}

\clearpage
\section{Guide to the formalization}\label{app:lean}
The six selected statements are in the namespace \texttt{FitchClock}.
\begin{itemize}
\item \textbf{Theorem A.} The declaration \texttt{coin\_iff} gives the classification
for the recursive coin comparator. The identity \texttt{coinSum\_eq\_scoin}
in Section~2 identifies the recursive score with the dyadic sum on every tree.
\item \textbf{Theorem B.} The declaration \texttt{clock\_iff} gives the classification
for the single-leaf comparator. The common product is read along the leftmost path.
\item \textbf{Equation~\eqref{eq:T3}.} The declaration \texttt{threeLeaf\_gap} states
the accuracy difference for any real parameters and any nonempty alphabet.
This polynomial identity extends beyond its probabilistic interpretation.
Theorem~\ref{thm:neg} uses its clock specialization.
\item \textbf{Corollary~\ref{cor:strict}.} The declarations \texttt{coin\_strict} and
\texttt{clock\_strict} give the two strict comparisons. For $r=6,7,8$,
\texttt{strict\_coordinates} tracks the two positive contrasts.
\end{itemize}

\paragraph{Supporting results in the library.}
The following results in the namespace \texttt{Fitch} support the six statements.
Using the symmetric kernel, \texttt{pathLaw\_eq} composes the transitions along any
list of edge labels. The identity \texttt{coinLaw\_eq} computes the output
distribution by averaging the two child laws after transport. The diagonal
entries give the two comparison formulas. The theorem \texttt{failure\_region}
gives the exact strict sign interval of Theorem~\ref{thm:neg}, excluding $b=1$.
The sign calculation also permits $a>1$ as an algebraic extension only.
The theorem \texttt{exp\_generator} evaluates the matrix exponential,
and \texttt{clock\_iff\_time} shows that two paths have the same product
exactly when they have the same elapsed time. Theorems \texttt{uniform\_root} and
\texttt{class\_uniform} justify averaging over root states and grouping
sets by size and root membership.

\paragraph{Scope of the coefficient calculations.}
The library checks the algebra for $W$ and $\Gamma$ given the conditional
averages in Proposition~\ref{prop:split}, including the sign and threshold
bounds. The counting argument for those averages and the coupling argument
are given on paper. The main comparisons use direct counts of set pairs.
Lean checks the resulting polynomial certificates independently of the
search that found them. The loss optimizations and figure are numerical.

\paragraph{Availability.}
The \href{https://github.com/lixiviant-ai/palomar-fitch-clock/tree/119806ee71e52af7627fe72c51e87f6520022993}{Lean sources on GitHub} include the exact certificates.

\paragraph{AI assistance.}
The author directed the project. The main AI tools were Gemini Neon and GPT Astra 6.3.
AI assistance included mathematical development, Lean formalization and manuscript
preparation. Codex assisted with the Lean development, the manuscript revision
and the submission files. No independent human statement review or peer review
is reported.

\end{document}